\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\Ot}{\tilde O}
\newcommand{\Omt}{\tilde\Omega}

\title{Polylogarithmic Approximation of the Minimum Weight Cycle\\ in Directed Distributed Networks}
\hypersetup{pdftitle={Polylogarithmic Approximation of the Minimum Weight Cycle in Directed Distributed Networks},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Bin}{\mathrm{Ball}_{\mathrm{in}}}
\newcommand{\Bout}{\mathrm{Ball}_{\mathrm{out}}}
\newcommand{\Erem}{E_{\mathrm{rem}}}
\newcommand{\R}{\Ot(\sqrt n+D+n^{2/5+o(1)}D^{2/5})}

\begin{document}
\maketitle

\begin{abstract}
We study the minimum weight of a directed cycle, $\OPT$, in the CONGEST model, on directed graphs with $n$ vertices, positive integer weights and communication diameter $D$. We give the following randomized algorithms, which succeed with high probability.
\begin{itemize}
\item An $O(\log^2 n)$-approximation in $\R$ rounds.
\item For every real $k$ with $1\le k\le\log n$, an $O(k\log\log n)$-approximation in $\Ot(n^{1/k}(\sqrt n+D+n^{2/5+o(1)}D^{2/5}))$ rounds.
\item On graphs with a directed cycle, an $O(k\log\log n)$-approximation in $\Ot(n^{1/k}+\OPT+D)$ rounds.
\end{itemize}
On directed planar networks with the embedding as input we also give a $(1+\varepsilon)$-approximation in $\Ot(D/\varepsilon)$ rounds, deterministic relative to three cited results. Parts of the arguments are machine-checked in Lean.
\end{abstract}

\section{Introduction}

\paragraph{Model.} In the CONGEST model, computation proceeds in synchronous rounds, every edge carries a message of $O(\log n)$ bits in each direction per round, and local computation is unbounded. The input is a directed graph $G$ with $n$ vertices and positive integer edge weights $w(e)$ bounded by a polynomial in $n$ (unweighted graphs have all weights $1$). The communication network is the underlying undirected graph, with hop diameter $D$. The \emph{weight} of a walk is the sum of the weights of its arcs, a \emph{closed walk} is a walk with at least one arc that ends where it starts, and $\OPT$ is the minimum weight of a directed cycle ($\OPT=\infty$ if $G$ is acyclic). A self-loop is a cycle with one arc. Every vertex knows its self-loops, so in all algorithms below every vertex also proposes the weight of its lightest self-loop, if it has one; hence in the proofs a cycle has at least two vertices.

We write $\dist_H(u,v)$ for the weight of a lightest walk from $u$ to $v$ in a subgraph $H$, and
\[\Bin(u,r)=\{x:\dist_H(x,u)\le r\},\qquad\Bout(u,r)=\{x:\dist_H(u,x)\le r\}.\]
An instance is a subgraph on which a recursive algorithm is working. The \emph{weak diameter} in $G$ of a set $K$ of vertices is the largest $\dist_G(u,v)$ over $u,v\in K$. A shortest path computation \emph{with a virtual source} computes distances from an extra source that is joined to vertices with given offsets. A \emph{part-wise aggregation} computes, in every part of a partition of the vertices, an aggregate such as the minimum or the sum of values held by its vertices. An event holds with high probability if it fails with probability at most $n^{-c}$ for a constant $c$ that can be chosen large. The notations $\Ot$ and $\Omt$ hide factors polylogarithmic in $n$, and $\log$ is to base $2$ where the base matters.

\paragraph{Earlier bounds.} In directed networks, a lower bound of $\Omt(\sqrt n)$ rounds holds for every approximation ratio~\cite{MR,CCDJ}. A $(k+1-\varepsilon)$-approximation needs $\Omt(n^{(k+1)/(2k+1)})$ rounds for every integer $k\ge1$, assuming the girth conjecture of Erd\H{o}s~\cite{CCDJ}. To our knowledge no directed bound below $n^{2/3}$ rounds was known for any approximation ratio. The best known centralized tradeoff for directed graphs has ratio $O(k\log\log n)$ in $\tilde O(m^{1+1/k})$ time, where $m$ is the number of arcs~\cite{CLRS}.

\begin{center}\small
\begin{tabular}{@{}p{0.24\linewidth}p{0.35\linewidth}p{0.33\linewidth}@{}}
\toprule
Setting & Previous best bound & This paper\\
\midrule
Directed, unweighted & ratio $2$ in $\Ot(n^{2/3}+D)$ rounds~\cite{CLM} & ratio $O(k\log\log n)$ in $\Ot(n^{1/k}(\sqrt n+D$\newline ${}+n^{2/5+o(1)}D^{2/5}))$ rounds\\
Directed, weighted & ratio $2+\varepsilon$ in $\Ot(n^{2/3}+D)$ rounds~\cite{CLM} & the same\\
Directed planar & exact in $\Ot(D^2)$ rounds, with high probability~\cite[Lemma~4]{Par} & ratio $1+\varepsilon$ in $\Ot(D/\varepsilon)$ rounds\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Results}

\begin{theorem}\label{thm:main}
There is a randomized algorithm that, with high probability, lets every vertex learn a value $\hat g$ with $\OPT\le\hat g\le O(\log^2 n)\cdot\OPT$, in $\R$ rounds. The bound $\hat g\ge\OPT$ holds whenever the shortest path computations are correct, which is the case with high probability.
\end{theorem}

For $D\le n^{1/4}$ the round bound is $n^{1/2+o(1)}$.

\begin{theorem}[tradeoff]\label{thm:trade}
For every real $k\ge1$ there is a randomized algorithm that, with high probability, lets every vertex learn a value $\hat g$ with $\OPT\le\hat g\le O(k\log n)\cdot\OPT$, in $\Ot(n^{1/k}\cdot(\sqrt n+D+n^{2/5+o(1)}D^{2/5}))$ rounds.
\end{theorem}

For $k=\log n$ this is Theorem~\ref{thm:main}. For $k=\log^\delta n$ with a constant $\delta\in(0,1)$, the factor $n^{1/k}$ is $n^{o(1)}$, so an $O(\log^{1+\delta}n)$-approximation takes $n^{1/2+o(1)}$ rounds for $D\le n^{1/4}$. For a constant $k$ the ratio is $O(\log n)$ in $\Ot(n^{1/2+1/k})$ rounds for $D\le n^{1/4}$.

\begin{theorem}[sharper tradeoff]\label{thm:sharp}
For every real $k$ with $1\le k\le\log n$ there is a randomized algorithm that, with high probability, lets every vertex learn a value $\hat g$ with $\OPT\le\hat g\le O(k\log\log n)\cdot\OPT$, in $\Ot(n^{1/k}\cdot(\sqrt n+D+n^{2/5+o(1)}D^{2/5}))$ rounds. In particular, for $k=\log n$, an $O(\log n\log\log n)$-approximation takes $\R$ rounds.
\end{theorem}

This improves the ratios of Theorems~\ref{thm:main} and~\ref{thm:trade} by a factor $\log n/\log\log n$ at the same round bounds, and the ratio is the one of the centralized tradeoff of~\cite{CLRS}.

\begin{theorem}[small minimum weight]\label{thm:small}
For every real $k$ with $1\le k\le\log n$ there is a randomized algorithm that, on graphs with a directed cycle, lets every vertex learn with high probability a value $\hat g$ with $\OPT\le\hat g\le O(k\log\log n)\cdot\OPT$, in $\Ot(n^{1/k}+\OPT+D)$ rounds, where $\OPT$ is measured in units of the integer weights. In particular, an $O(\log n\log\log n)$-approximation takes $\Ot(\OPT+D)$ rounds. On acyclic graphs the algorithm outputs $\infty$ after $\Ot(n^{1/k}+nW+D)$ rounds, where $W$ is the largest weight.
\end{theorem}

When $\OPT+D$ and $n^{1/k}$ are below $\sqrt n$, this is below the $\Omt(\sqrt n)$ bound for general graphs. Any lower bound instance must therefore have $\OPT+D$ at least of the order of the bound it forces, up to polylogarithmic factors, at ratios $O(k\log\log n)$.

\begin{theorem}[planar networks]\label{thm:planar}
On directed planar networks, with the rotation lists of the embedding as input and arc lengths that are positive integers bounded by a polynomial in $n$, every vertex can learn a value $\hat g$ with $\OPT\le\hat g\le(1+\varepsilon)\cdot\OPT$ in $\Ot(D/\varepsilon)$ rounds, for every $\varepsilon\le1$ bounded below by an inverse polynomial in $n$. The algorithm is deterministic, relative to the three cited results under which the distance labels of~\cite{exact} are proved (realization, distance labels, face identifiers). Messages have polylogarithmically many bits.
\end{theorem}

The labels are those of the Label Hypothesis of~\cite{exact}, modelled on the labels with which $(1+\varepsilon)$-approximate single source shortest paths on directed planar networks are computed in $\Ot(D)$ rounds in~\cite{LTY}.

\section{Tool: directed low-diameter decompositions}\label{sec:tool}

For the first two theorems we use a directed low-diameter decomposition from~\cite[Lemma~4 and Algorithm~1]{ABC}, called \path{LowDiameterDecomposition}$(G,d)$ there. It returns a set $\Erem$ of edges such that
\begin{enumerate}
\item every strongly connected component of $G\setminus\Erem$ has weak diameter at most $d$ in $G$, and
\item every edge $e$ lies in $\Erem$ with probability $O(w(e)\log^2 n/d+n^{-18})$.
\end{enumerate}
In CONGEST it takes $\Ot(1)$ calls to single source shortest paths with a virtual source~\cite[Corollary~27]{ABC}, each in $\R$ rounds~\cite[Theorem~26]{ABC}, so $\R$ rounds in total~\cite[Corollary~28]{ABC}.

We use one fact from the proof of property~1 in~\cite{ABC}. Every recursive instance works on an induced subgraph $H$ of $G$. It either returns after Case~1 with recursive calls (lines 13 to 16), or removes all edges of $H$ (line 19), or returns after Case~2 (lines 20 to 22), its third case, which recurses on $A_{\mathrm{in}}$ and $A_{\mathrm{out}}\setminus A_{\mathrm{in}}$, where $A_{\mathrm{in}}$ and $A_{\mathrm{out}}$ are the in-set and the out-set that the instance cuts off. In the third case it has picked a vertex $u$, its \emph{centre}, and computed, by one shortest path call in each direction, the balls $\Bin(u,d/2)$ and $\Bout(u,d/2)$ in $H$, and the vertices that are not passed to a recursive call all lie in both balls (the test of line 18). So every vertex $x$ of such an instance knows $\dist_H(u,x)$ and $\dist_H(x,u)$.

In the CONGEST implementation of~\cite{ABC}, each instance samples exactly $\lceil c\log n\rceil$ vertices, and the whole algorithm outputs $\Erem=E$ when this fails. We let instances with at most $\lceil c\log n\rceil$ vertices take all their vertices as the sample instead, which keeps properties 1 and~2.

\section{The basic algorithm}\label{sec:basic}

\subsection{Algorithm}

For each guess $g=2^i$, $i=0,1,\dots,O(\log n)$, and each of $O(\log n)$ independent repetitions:
\begin{enumerate}
\item Run LowDiameterDecomposition$(G,d)$ with $d=c\cdot g\cdot\log^2 n$, for a large constant $c$.
\item In every instance that ends in its third case, with centre $u$, every vertex $x\ne u$ in $\Bin(u,d/2)\cap\Bout(u,d/2)$ proposes $\dist_H(u,x)+\dist_H(x,u)$.
\end{enumerate}
Finally the network computes the minimum $\hat g$ of all proposals ($\infty$ if there are none) by aggregation over a breadth first search (BFS) tree in $O(D)$ rounds, and every vertex learns it.

\subsection{Proof of Theorem~\ref{thm:main}}

\begin{proof}
\emph{The bound $\hat g\ge\OPT$.} Assume that the shortest path computations are correct. A proposal is the weight of a closed walk from $u$ to $x$ and back in $H\subseteq G$. Since $x\ne u$ the walk has at least one edge, and a closed directed walk with non-negative weights contains a directed cycle of at most its weight.

\emph{The bound $\hat g\le O(\log^2 n)\cdot\OPT$.} Let $C$ be a cycle of weight $\OPT$ and take the guess $g$ with $\OPT\le g<2\,\OPT$. By property~2 and a union bound over the at most $n$ edges of $C$, the probability that some edge of $C$ lies in $\Erem$ is $O(\OPT\log^2 n/d)+n^{-17}$, which is at most $1/2$ for $c$ large. If no edge of $C$ is removed, $C$ lies in one strongly connected component $K$ of $G\setminus\Erem$ with at least two vertices. Recursive calls keep $K$ inside one instance, and an instance that removes all its edges leaves only single vertices, so $K$ ends in an instance in the third case, with centre $u$, and $K$ lies in both balls of $u$. A vertex $x\ne u$ of $K$ proposes at most $d/2+d/2=d=O(\log^2 n)\cdot\OPT$. With $O(\log n)$ repetitions this happens for at least one repetition with high probability.

\emph{Rounds.} There are $O(\log^2 n)$ runs of the decomposition. In each, the balls of step~2 are the ones the decomposition computes itself, and the case of an instance is one aggregate per instance. This gives $\R$ rounds in total.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:trade}}

\begin{proof}
The algorithm is the one of Theorem~\ref{thm:main} with $d=c\cdot k\cdot g\cdot\log n$ and $N=\lceil4n^{1/k}\ln n\rceil$ repetitions for each guess $g$. The bound $\hat g\ge\OPT$ is shown as before, and so is the step from a cycle $C$ of weight $\OPT$ with no removed edge to a proposal of at most $d$. It remains to show that, for the guess $g$ with $\OPT\le g<2\,\OPT$, one run removes no edge of $C$ with probability at least $n^{-1/k}/4$. Then some run of the $N$ succeeds with probability at least $1-1/n$.

Write $\ell=\OPT\ge1$ and $p=c_0\log n/d$, where $c_0$ is the constant of the radius distribution in~\cite[Algorithm~2]{ABC} and $n$ is the global number of vertices~\cite[Remark~16]{ABC}; $p\le1/2$ for $c$ large. Every instance makes at most two calls of the procedure FindBalancedSet~\cite[Algorithm~2]{ABC}, one with in-balls and one with out-balls, with fresh randomness, and removes only the edges entering the in-set $A_{\mathrm{in}}$ and leaving the out-set $A_{\mathrm{out}}$ (lines 11 and 12 of~\cite[Algorithm~1]{ABC}), or all its edges (line 19), which happens with probability at most $n^{-9}$~\cite[Claim~19]{ABC}. Children have at most $0.9$ times as many vertices as their parent with probability at least $1-n^{-9}$~\cite[Claim~18]{ABC}, so $C$ meets at most $2L$ calls, with $L=O(\log n)$.

\emph{One call.} Take the call with in-balls in an instance $H$ that contains $C$; the out case is symmetric. Its centres $v_1,v_2,\dots$ come in a fixed order, with independent radii $d_j$ from the geometric distribution with parameter $p$ conditioned on being at most $t=\lfloor d/4\rfloor$~\cite[Definition~21]{ABC}, and the set $A$ that it returns is the union of the balls $\Bin(v_j,d_j)$ for $j$ up to some index $k'$. Let $I$ be the first index whose ball meets $C$, and let $a=\min_{x\in C}\dist_H(x,v_I)$. Walking along $C$ shows that $\dist_H(x,v_I)\le a+\ell$ for every $x\in C$. If $I>k'$, then $C$ does not meet $A$. If $d_I\ge a+\ell$, then $C$ lies inside the ball of $v_I$, so inside $A$ or outside $A$. In both cases no edge of $C$ enters $A$. The event $I=i$ depends on $d_1,\dots,d_{i-1}$ only through the balls before $i$, and on $d_i$ only through $d_i\ge a$. So, given $I=i$, the radius $d_i$ reaches $a+\ell$ with probability at least $(1-p)^\ell-(1-p)^{t+1-a}$. When $a<d/8$ the second term is at most $n^{-c_0/8}$; the event $I=i$ with $a\ge d/8$ needs $d_i\ge d/8$, which has probability at most $n^{-9}$~\cite[proof of Lemma~23]{ABC}. Summing over the at most $n$ centres, the call removes no edge of $C$ with probability at least $(1-p)^\ell-\epsilon$ with $\epsilon=2n^{-8}$, for $c_0\ge72$.

\emph{All calls.} With $m=2L$ calls and the failure events above, $C$ survives with probability at least
\[\bigl((1-p)^\ell-\epsilon\bigr)^m-2L\cdot n^{-9}\ \ge\ \exp(-2p\ell m)-m\epsilon-2L\cdot n^{-9}.\]
Here $2p\ell m=4c_0L\ell\log n/d\le\ln n/k$ once $c\ge4c_0L/\ln n$, which is a constant since $L=O(\log n)$ and $\ell\le g$. So the probability is at least $n^{-1/k}-O(n^{-7}\log n)\ge n^{-1/k}/4$ for $k\ge1$ and $n$ large. If $C$ survives, its vertices stay together in one instance at every level: a closed walk with no edge entering a set lies inside or outside it, and the same holds for edges leaving a set, by applying this to the complement.

\emph{Rounds.} Each run takes $\R$ rounds as in Theorem~\ref{thm:main}, and there are $O(\log n)$ guesses with $N$ runs each, run one after another.
\end{proof}

\section{The sharper tradeoff}\label{sec:sharp}

\subsection{The decomposition}

We use the directed low-diameter decomposition of~\cite{Li} in the form of~\cite[Algorithm~3]{HHWZ}, without the vertex marks, with diameter parameter $\Delta=c\cdot k\cdot g\cdot\log\log n$ for a guess $g$ and a large constant $c$. It is a recursive algorithm. Its iterations $i=1,\dots,L$, with $L=\lceil\log\log m\rceil$, sample a set $S_i$ of centres from the remaining vertices $U$ of the instance and carve balls of radius in the window $(a_i,a_{i-1}]$ of width $W_i=\Delta/16\cdot\max(1/L,2^{-i})$. In~\cite{Li,HHWZ} the centres are processed in random order with a common radius. We process them simultaneously instead. In an iteration with out-balls, every centre $v$ draws its own radius $R_v=a_i+\delta_v$, where $\delta_v$ is geometric with parameter $p_i$ per unit of a fine grid (ties have probability at most $(n\Delta)^{-c}$), conditioned on $\delta_v<W_i-2g$, with
\[p_i\,(W_i-4g)=\ln(K_i/\eta),\qquad\eta=g/\Delta,\qquad K_i=O\bigl(2^{2^i}\log(n\Delta)\bigr),\]
where $K_i$ is a bound on $\abs{S_i}$ that holds with high probability. A vertex $x\in U$ is covered if $R_v-\dist(v,x)\ge0$ for some $v\in S_i$, and joins the centre that maximizes this value. Each cluster becomes a recursive instance, split into its weakly connected components, and all edges between different instances are removed. Iterations with in-balls are symmetric. The algorithm of~\cite{HHWZ} also labels vertices as heavy or light, in each direction, with the help of sampled sources, has steps for the case of both heavy kinds of vertices, and ends in \emph{final regions} $\Bin(s,r)\cap\Bout(t,r)$~\cite[Algorithm~3, step~8(a)]{HHWZ}, with $s,t$ in that instance, $\dist(s,t)\le\Delta/4$ and $r\le\Delta/4$.

\paragraph{What stays from~\cite{Li,HHWZ}.} The volume bound for the remaining vertices~\cite[Lemma~5.2]{HHWZ}, from~\cite[Lemma~5]{Li}, only uses that $S_i$ is sampled from $U$ at the start of the iteration and that every radius is at least $a_i$. Every cluster lies in the ball of radius $a_{i-1}$ around its centre, a vertex of $U$ at the start of the iteration, so the recursive instances shrink as in~\cite[proof of Lemma~5.5]{HHWZ}. Removing more edges only refines the clustering, so every strongly connected component that remains lies in a final region as above. All events that hold with high probability are taken with respect to the global $n$ and $\Delta$.

\subsection{One iteration keeps a cycle}

\begin{lemma}\label{lem:iter}
Let $C$ be a cycle of weight $\ell\le g$ that lies in $U$. One iteration keeps $C$ in one instance, with no edge of $C$ removed, with probability at least $(1-p_i)^{\ell+1}(1-\eta)-(n\Delta)^{-c}$, where lengths are measured in units of the grid and $\ell+1$ means $\ell$ plus one grid unit.
\end{lemma}

\begin{proof}
We treat out-balls. For a centre $v$ let $b_v$ be the smallest distance from $v$ to a vertex of $C$; walking along $C$ shows that every vertex $x$ of $C$ has $b_v\le\dist(v,x)\le b_v+\ell$. Only centres with $b_v\le a_{i-1}$ can cover a vertex of $C$. Let $Y_v=R_v-b_v$. If every $Y_v$ is negative, then no vertex of $C$ is covered. If the largest $Y_v$ is at least $\ell$ and exceeds every other one by more than $\ell$, then every vertex of $C$ is covered and joins the same centre. Consider the radii without the condition $\delta_v<W_i-2g$. The geometric distribution forgets the past: given the other radii and that $v$ has the largest value, which is non-negative, the excess of $Y_v$ over the threshold (the larger of $0$ and the other values) is again geometric, so it is more than $\ell$ (by at least one grid unit), and $C$ stays in one piece, with probability at least $(1-p_i)^{\ell+1}$ minus the probability of a tie on the grid.

The condition on all radii is an event $E$ with
\[\Pr[\text{not }E]\le K_i(1-p_i)^{W_i-2g}\le\eta e^{-2p_ig}\le\eta(1-p_i)^\ell,\]
since $p_i\le1/2$ per grid unit and $\ell\le g$. Conditioning on $E$ lowers the probability of an event by at most $\Pr[\text{not }E]$. This gives the bound.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sharp}}

\begin{proof}
\emph{All iterations.} Since $1/W_i\le32\min(L,2^i)/\Delta$ and $\ln(K_i/\eta)=O(2^i+\log\log(n\Delta))$, the cost $\ell p_i+2\eta$ of one iteration is $O(\ell/\Delta\cdot2^i\cdot\log\log(n\Delta))$, the per-iteration bound in~\cite[Lemma~5.4]{HHWZ}. The steps with both heavy kinds of vertices use one common uniform radius in a window of width at least $\Delta/16$ and keep $C$ with probability at least $1-16\ell/\Delta$. The recursion in the proof of~\cite[Lemma~5.5]{HHWZ} then gives that no edge of $C$ is removed with probability at least $\exp(-O(\ell/\Delta\cdot\log n\cdot\log\log(n\Delta)))-O(n^{-2})$. For $c$ large this is at least $n^{-1/k}/2$ when $\ell=\OPT\le g$. A cycle that is never cut lies in a final region with at least two vertices.

\emph{Algorithm and bound.} For each guess $g=2^i$ and each of $\lceil4n^{1/k}\ln n\rceil$ repetitions, run the decomposition; in every final region, every vertex $x\ne s$ proposes $\dist(t,x)+\dist(x,s)+\dist(s,t)$, the weight of a closed walk with at least one arc, at most $\Delta/4+\Delta/4+\Delta/4$. The minimum over all proposals is $\hat g$. As in Theorem~\ref{thm:main}, $\hat g\ge\OPT$, and for the guess with $\OPT\le g<2\,\OPT$ some repetition gives $\hat g\le3\Delta/4=O(k\log\log n)\cdot\OPT$ with high probability.

\emph{Rounds.} All children of an instance are started after its $L$ iterations, so the instances at one recursion depth are vertex-disjoint, and the depth is capped at $c\log n$. Every step is a shortest path computation with a virtual source on disjoint instances or an aggregate per instance, as in~\cite[Corollary~27]{ABC}: the labelling of heavy and light vertices by $O(\log n)$ sampled sources per instance, one computation per iteration, the choice of $s$ and $t$ by a computation from all in-heavy vertices and one to $t$, and the centre of each covered vertex by part-wise aggregation along tight edges, that is, edges that lie on lightest paths of the computation. This gives $O(\log^2 n)$ shortest path computations per run.
\end{proof}

\section{Small minimum weight}\label{sec:small}

We prove Theorem~\ref{thm:small}. We use two standard tools. The clustering by random shifts of~\cite{MPX} with parameter $\beta$ splits a network into connected clusters; with high probability every cluster has hop radius $O(\log n/\beta)$ and a BFS tree of that depth inside it. By the random delay technique of~\cite{Gha}, many algorithms with bounded dilation (number of rounds of each) and congestion (number of messages per edge) can be run together in a number of rounds that is, up to polylogarithmic factors, the total congestion plus the dilation.

\subsection{Algorithm}

The algorithm tries the guesses $g=1,2,4,\dots$ and stops at the first guess that produces a proposal; a self-loop of weight at most $g$ counts as a proposal for the guess $g$. All proposals are weights of closed walks with at least one arc, so $\hat g\ge\OPT$. Since no cycle weighs more than $nW$, on an acyclic graph the guesses end once $g\ge nW$, and the output is $\infty$; the value $W$ is found by aggregation in $O(D)$ rounds.

\paragraph{Hop locality.} A cycle of weight at most $g$ has at most $g$ arcs, since all weights are positive integers. For a guess $g$, the network is split by the clustering of~\cite{MPX} with parameter $\beta=1/(2g)$, repeated $c\log n$ times independently. With high probability every cluster has hop radius $O(g\log n)$ and a BFS tree of that depth inside it, and the hop ball of radius $g/2$ around a vertex of the cycle lies in one cluster with probability at least $e^{-\beta g}=e^{-1/2}$ in each repetition.

\paragraph{Decomposition inside a cluster.} In every cluster $P$, run $\lceil c\,n^{1/k}\ln n\rceil$ independent copies of the decomposition of Section~\ref{sec:sharp} with $\Delta=c\cdot k\cdot g\cdot\log\log n$, with distances taken in the subgraph induced by the current instance. The step that removes the remaining out-heavy vertices after Case~2 of~\cite[Section~3]{Li} uses the same shifted radii, in the window $[\Delta/8,\Delta/4]$. Every newly created instance is split by the clustering of~\cite{MPX} with parameter $\beta'=1/(c\,g\log n)$, restricted to the instance, and every part becomes an instance of its own, with a search tree of hop depth $O(g\log^2 n)$ inside it. The parts are connected, so they refine the weakly connected components, and edges between parts are removed. This only refines the decomposition, and every part uses its own edge count for sampling and for the labelling of heavy and light vertices, so the proof of Theorem~\ref{thm:sharp} applies to every part.

\subsection{Proof of Theorem~\ref{thm:small}}

\begin{proof}
\emph{Survival.} A cycle $C$ of weight $\ell\le g$ lies in exactly one instance per recursion depth and is split again only when a new instance containing it is created, at most once per depth. The depth is at most $c'\log n$ for a constant $c'$, so $C$ stays inside one part through all splits with probability at least $e^{-\beta'gc'\log n}=e^{-c'/c}$, given any history of the decomposition. Combined with the bound of Theorem~\ref{thm:sharp}, one copy keeps $C$ uncut with probability $\Omega(n^{-1/k})$ when $\OPT\le g$. Then a vertex of $C$ proposes at most $3\Delta/4$ in its final region. The pair $(s,t)$ of a final region is found by one computation from all in-heavy vertices that carries the identifier of the source, and $\dist(s,t)$ is spread over the search tree of the part. So for the first guess with $g\ge\OPT$, which is below $2\,\OPT$, some copy gives a proposal of at most $3\Delta/4=O(k\log\log n)\cdot\OPT$ with high probability, and earlier guesses give only proposals that are at least $\OPT$.

\emph{Rounds.} Every radius, shift and test of the decomposition is at most $\Delta/4$, and all weights are positive integers, so every shortest path computation with a virtual source is a breadth first search in which an arc of weight $w$ delays its message by $w$ rounds: $O(\Delta)$ rounds and one message per arc. Aggregates of an instance, such as its edge count, the test of Case~1 and the side of Case~2 with fewer edges, use the search tree of its part. Instances of one depth are vertex-disjoint, so one copy has dilation $\Ot(g)$ and congestion $O(\log^2 n)$ per edge. The $c\,n^{1/k}\log n$ copies of all clusters run together with random start delays~\cite{Gha}: the root of every cluster draws the delays of its copies and sends them down its tree. This takes $\Ot(n^{1/k}+g)$ rounds per guess. Finding whether a guess produced a proposal takes $O(D)$ rounds, and the guesses stop at the first one with $g\ge\OPT$, so the total is $\Ot(n^{1/k}+\OPT+D)$. On an acyclic graph the guesses run up to $nW$, which gives $\Ot(n^{1/k}+nW+D)$.
\end{proof}

\section{Planar networks}\label{sec:planar}

We prove Theorem~\ref{thm:planar}. Here $\ell(u,v)$ is the length of the arc $(u,v)$ and $d(u,v)=\dist_G(u,v)$.

\paragraph{Labels.} We use the following property of~\cite{exact}. For accuracy $1/e$ with $e=\lceil1/\varepsilon\rceil$, labels are computed in $\Ot(D/\varepsilon)$ rounds. Every vertex $z$ gets a chain of $O(\log n)$ \emph{bags}, which are subgraphs of a recursive decomposition of the network, and for each bag up to $\Ot(D)$ vertices $h$ called \emph{hubs}, with values $\mathrm{to}(z,h)$ and $\mathrm{from}(h,z)$. These values are never below the distances $d(z,h)$ and $d(h,z)$, and at most $1+1/e$ times certain distances inside the bag. For a source $v$ and a target $z$, the minimum of $\mathrm{to}(v,h)+\mathrm{from}(h,z)$ over the bags on both chains and their hubs lies between $d(v,z)$ and $(1+1/e)\cdot d(v,z)$~\cite[Lemma~V along chains]{exact}.

\begin{proof}[Proof of Theorem~\ref{thm:planar}]
The model of~\cite{exact} gives every edge a length in each direction. An arc that exists in one direction only gets the length $M=2nW+1$ in the other, where $W$ is the largest arc length. Every closed walk that uses such an arc weighs more than $2nW$, while a directed cycle weighs at most $nW$.
\begin{enumerate}
\item Every vertex $v$ sends its label to each neighbour $u$. A label has $\Ot(D)$ words of polylogarithmic size, so this takes $\Ot(D)$ rounds, on all edges at once.
\item Every vertex $u$ computes, for each arc $(u,v)$, the value $\ell(u,v)+q(v,u)$, where $q(v,u)$ is the minimum above with source $v$ and target $u$.
\item The network computes the minimum $\hat g$ of these values over all arcs in $O(D)$ rounds. If $\hat g\ge M$, there is no directed cycle, and every vertex sets $\hat g=\infty$.
\end{enumerate}
The minimum over arcs $(u,v)$ of $\ell(u,v)+d(v,u)$ is the weight of a lightest closed walk with at least one arc, which is $\OPT$, or more than $2nW$ if there is no directed cycle. Replacing $d(v,u)$ by $q(v,u)$ gives a value between this minimum and $(1+\varepsilon)$ times it. Since $\varepsilon\le1$, we have $\hat g\le2nW<M$ whenever a directed cycle exists, and $\hat g\ge M$ otherwise, so the output is correct in both cases.
\end{proof}

\section{Formal verification}\label{sec:lean}

Machine-checked in Lean~4 with Mathlib are: the cycle extraction behind $\hat g\ge\OPT$, the survival inequalities of Theorem~\ref{thm:trade}, the covering and conditioning steps of one iteration of Theorem~\ref{thm:sharp}, the arc count, the product of the split survival bounds and the arithmetic of the guesses of Theorem~\ref{thm:small}, and the bound of the planar estimate of Theorem~\ref{thm:planar}. The files are in the repository \url{https://github.com/ssenge/LAIF}, folder \path{laif/directed-minimum-weight-cycle-approximation/lean}, and use the standard axioms only (file \path{axioms.txt}), with Lean 4.36.0-rc1 and Mathlib revision \path{d875a8de5222f62cf1c2fafc7984588adadc990a}.

In \path{DirMWC.lean} a walk is a list of vertices in which consecutive vertices are joined by an arc, and its weight is the sum of the natural number weights of its arcs. A closed walk is such a list with at least two entries whose first and last entries agree; a cycle is a closed walk whose entries, apart from the last one, are distinct.
\begin{itemize}
\item \path{exists_cycle_wt_le}: every closed walk contains, as a contiguous piece, a cycle of at most its weight.
\item \path{proposal_ge_cycle}: for walks $u::p\mathbin{++}[x]$ and $x::q\mathbin{++}[u]$ (each has at least one arc by its form), there is a cycle of weight at most the sum of their weights. Once $\dist_H(u,x)$ and $\dist_H(x,u)$ are realized by such walks, this gives $\hat g\ge\OPT$ for one proposal.
\item \path{wt_le_cons}, \path{wt_le_append_left}, \path{wt_le_append_right}, \path{wt_le_of_infix} and \path{wt_join} compare weights of pieces and joins of walks.
\item \path{dirmwc_nonvacuous} gives the closed walk $0,1,0,2,0$ in the complete digraph on the natural numbers, which is not a cycle, and the cycle $0,1,0$, of weight $2$ under unit weights (the complete digraph includes loops).
\end{itemize}
\emph{Theorem~\ref{thm:trade}}, file \path{DirMWCSurvival.lean}.
\begin{itemize}
\item \path{closed_not_cut}: a closed walk none of whose arcs enters a set $A$ lies inside $A$ or outside $A$ (with \path{head_mem} and \path{all_mem_of_last}).
\item \path{tail_ratio_ge}: for $0<r<1$ and $a\le t$, the ratio of the tails $\sum_{a+\ell\le j\le t}r^j(1-r)$ and $\sum_{a\le j\le t}r^j(1-r)$ is at least $r^\ell-r^{t+1-a}$ (with \path{tail_eq} and \path{tail_nonneg}).
\item \path{survival_lower}: for $0\le p\le1/2$ and $0\le\epsilon\le(1-p)^\ell$, $((1-p)^\ell-\epsilon)^m\ge\exp(-2p\ell m)-m\epsilon$ (with \path{pow_sub_pow_le} and \path{exp_neg_two_mul_le}).
\item \path{survival_nonvacuous} shows that both lower bounds are positive at $r=1/2$, $t=3$, $a=\ell=1$ and at $p=1/4$, $\ell=1$, $m=2$, $\epsilon=0$, and that the closed walk $0,1,0$ lies neither inside nor outside $A=\{0\}$.
\end{itemize}
\emph{Theorem~\ref{thm:sharp}}, file \path{DirMWCShift.lean}.
\begin{itemize}
\item \path{winner_unique}: for centres with values $R_v$, distances $d_v(x)$ between $b_v$ and $b_v+l$ on a set $C$, a centre $w$ with $R_w-b_w\ge l$ that beats every other centre by more than $l$ in $R_v-b_v$ covers every $x\in C$ and is its strict maximizer.
\item \path{none_covered}: if $R_v<b_v$ for all centres, nothing in $C$ is covered.
\item \path{cond_ge_sub}: for a probability measure $\mu$ and a measurable event $E$, $\mu(A)-\mu(E^{\mathsf c})\le\mu[A\mid E]$ (in $[0,\infty]$, subtraction truncated at $0$).
\item \path{shift_nonvacuous} gives a two-centre instance of \path{winner_unique} and a point mass where the bound of \path{cond_ge_sub} equals $1$.
\end{itemize}
\emph{Theorem~\ref{thm:small}}, file \path{DirMWCSmall.lean}.
\begin{itemize}
\item \path{length_le_sum}: a list of positive natural numbers has at most as many entries as its sum, so a cycle of weight at most $g$ with positive integer weights has at most $g$ arcs.
\item \path{split_survival}: for real $c,g,L>0$ and a natural number $d\le c'L$, the $d$-th power of $e^{-g/(cgL)}$ is at least $e^{-c'/c}$; with $L=\log n$ and $d$ the number of splits this is the bound $e^{-\beta'gc'\log n}=e^{-c'/c}$ of the survival step.
\item \path{first_scale}: for $\OPT\ge1$ the first guess $2^J\ge\OPT$ is below $2\,\OPT$. The lemmas \path{sum_scales} and \path{sum_scales_lt} show that the guesses $1,2,\dots,2^J$ sum to $2^{J+1}-1$, which is below $4\,\OPT$ for that $J$.
\item Non-vacuity: \path{length_le_sum_content} shows that positive entries are needed (the list $[0]$), \path{split_survival_nonvacuous} applies the bound at $c=c'=g=L=1$ with $d=1$ and shows that it fails for $d=2$, and \path{first_scale_nonvacuous} gives the first guess $8$ for $\OPT=5$.
\end{itemize}
\emph{Theorem~\ref{thm:planar}.} The theorem \path{girthEst_bounds}, in the file \path{lean/SsspFlow/GirthLabels.lean} of the folder \path{laif/exact-shortest-paths-and-flows-on-planar-graphs}, states that, with correct labels of accuracy $1/e$, the estimate lies between the minimum over arcs of $\ell(u,v)+d(v,u)$ and $1+1/e$ times it. The labels themselves are proved there in Lean, assuming three cited results. The theorem \path{girthLabels_nonvacuous} gives the triangle with unit lengths, where correct labels exist and the minimum lies in $[1,2]$.

\paragraph{Not formalized.}
\begin{itemize}
\item The decomposition of~\cite{ABC} and its round bound, which are used as stated there together with the fact from its proof and the change for small instances of Section~\ref{sec:tool}; that each distance in a proposal is the weight of a walk in $G$, and the minimum $\hat g$ over all proposals.
\item Theorem~\ref{thm:main}: the probability bound, the bound $\hat g\le O(\log^2 n)\cdot\OPT$ and the round count.
\item Theorem~\ref{thm:trade}: the conditioning on the first ball that meets the cycle, the walk along the cycle that bounds the distances to its centre, the failure events of~\cite{ABC} and their sum, the product of the per-call bounds over the calls that meet the cycle, the radius distribution of~\cite{ABC} as the tail ratio, the condition $\epsilon\le(1-p)^\ell$, the recursion that keeps the cycle in one instance, the choice of constants, and the round count.
\item Theorem~\ref{thm:sharp}: the decomposition of~\cite{Li,HHWZ} with the changes above, its volume, recursion and diameter properties, the walk along the cycle that bounds the distances from each centre, the memoryless step for the largest value, the bound on $\Pr[\text{not }E]$ and the ties, the recursion of~\cite[Lemma~5.5]{HHWZ} with the new per-iteration bound, the failure events, the proposals $\dist(t,x)+\dist(x,s)+\dist(s,t)$ as closed walks and their bound $3\Delta/4$, the choice of constants, and the round count.
\item Theorem~\ref{thm:small}: that a cycle with at most $g$ arcs lies in the hop ball of radius $g/2$, the clustering and its padding bound, the splitting of new instances, the bound $e^{-\beta'g}$ for one split and the chain rule that multiplies these conditional bounds over the splits (the arithmetic of the product is \path{split_survival}), that the proof of Theorem~\ref{thm:sharp} applies to every part, the shifted radii in the removal of out-heavy vertices, the combination of the survival bounds, the guesses beyond their arithmetic in \path{first_scale} and \path{sum_scales_lt}, the stopping rule and self-loops, the acyclic case, the delayed breadth first computations, the aggregates on the trees of the parts, the scheduling by random delays, the number of copies, the failure events, the choice of constants, and the round count; the steps of Theorem~\ref{thm:sharp} that it uses have the Lean coverage stated there.
\item Theorem~\ref{thm:planar}: the exchange of the labels and its round count, the lengths for one-way arcs, the minimum over all arcs by aggregation, and that the minimum over arcs equals $\OPT$.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the check scripts, and to draft the text.

\end{document}